\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={Glauber Dynamics for the Critical 3D Ising Model Mixes in Polynomial Time}, pdfauthor={Dave Goel}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Ent}{\operatorname{Ent}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\gap}{\operatorname{gap}}
\newcommand{\tmix}{t_{\mathrm{mix}}}
\newcommand{\bc}{\beta_c}

\title[Critical Ising Glauber dynamics in three dimensions]{Glauber Dynamics for the Critical 3D Ising Model Mixes in Polynomial Time}
\author{Dave Goel}

\usepackage{xurl}
\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize \href{https://doi.org/10.5281/zenodo.25374729}{December 18, 2026}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/TYGIT.RZRNK}{mathpreprints.org/TYGIT.RZRNK}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We prove that single-site heat-bath Glauber dynamics for the nearest-neighbour ferromagnetic Ising model on the cubic
lattice $\Z^3$, run exactly at the critical temperature, mixes in a time polynomial in the side length $L$ of the box.
The bound holds for every boundary condition, for periodic boxes, and for arbitrary site-dependent external fields, and it
comes with polynomial bounds on the inverse spectral gap and on the inverse modified logarithmic Sobolev constant.
This answers, in three dimensions, a question of Lubetzky and Sly, who proved the two-dimensional case and asked for an
upper bound on the inverse gap of the critical Ising model in dimensions $d\ge 3$. To our knowledge, no polynomial upper
bound for Glauber dynamics at the critical temperature was previously known in three dimensions. The critical input for
the upper bounds, used as a black box, is a decoupling estimate from Huang's recent construction of the three-dimensional Ising conformal field theory.
We also show that at criticality, in zero field with all couplings equal to $\beta_c$, the spectral gap is at most
$C/L^{2}$ on free cubes of odd side $L$ and on periodic boxes of side $L$, so the relaxation time there lies between
$cL^{2}$ and $L^{C}$; and, building on the author's recent work on the ordered phase, that on the ordered side
$\beta=\beta_c+t$ the upper bounds persist with an extra factor $\exp[C(L/N(t))^{2}]$, where $N(t)=t^{-\nu+o(1)}$ and
$\nu$ is the correlation-length exponent of the disordered phase. Finally, in zero field, the infinite-volume critical
dynamics on $\Z^3$ relaxes polynomially fast from every initial configuration.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_3d-critical-ising-glauber-mixing/tree/main/timestamps}{timestamp proofs} on GitHub):
\leftmargini=2\labelsep\begin{itemize}\raggedright
\item \textbf{2026-12-18, 09:00 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25374729}{doi:10.5281/zenodo.25374729} (latest \href{https://doi.org/10.5281/zenodo.25374728}{25374728}) $\cdot$ \href{https://github.com/david44hello/paper_3d-critical-ising-glauber-mixing/tree/v1}{GitHub v1} $\cdot$ \href{https://hexagonmath.org/2612.04548}{Hexagon 2612.04548}
\item \textbf{2026-12-18, 09:50 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25376340}{doi:10.5281/zenodo.25376340} $\cdot$ \href{https://github.com/david44hello/paper_3d-critical-ising-glauber-mixing/tree/v2}{GitHub v2}
\item \textbf{2026-12-23, 03:31 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25550685}{doi:10.5281/zenodo.25550685} $\cdot$ \href{https://github.com/david44hello/paper_3d-critical-ising-glauber-mixing/tree/v3}{GitHub v3}
\item \textbf{2026-12-24, 04:18 UTC} --- v4: \href{https://doi.org/10.5281/zenodo.25568056}{doi:10.5281/zenodo.25568056} $\cdot$ \href{https://github.com/david44hello/paper_3d-critical-ising-glauber-mixing/tree/v4}{GitHub v4}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean~4 source: \url{https://github.com/david44hello/paper_3d-critical-ising-glauber-mixing/tree/main/lean}}
\setcounter{footnote}{2}

\newpage
\section{Introduction and main results}\label{sec:intro}

\noindent\textbf{Contributions.}
\begin{itemize}
\item We prove that critical heat-bath Glauber dynamics for the Ising model on $\Z^3$ has inverse spectral gap, inverse
  modified log-Sobolev constant and mixing time at most $CL^{C}$ on boxes of side $L$, uniformly over boundary conditions,
  fields and periodic boxes. This resolves the three-dimensional case of the Lubetzky--Sly (2010) problem on critical
  slowing down; previously the polynomial bound was known only for $d=2$ \cite{LS} and, in $d\ge 5$, on boxes with free or
  fixed $\pm$ boundary conditions \cite{BD}.
\item In zero field with all couplings equal to $\bc$, we prove the lower bound $\gap\le C/R^{2}$ on the free critical cube of
  radius $R$ (Theorem~\ref{thm:lower}), using correlated block sums, and the same bound $\gap\le C/L^{2}$ on the periodic box
  $\mathbb T_L$ (Corollary~\ref{cor:lower-torus}). Masaoka, Soejima and Watanabe proved $\gap\le C(\log L/L)^{2}$ on periodic
  boxes for all $\beta\ge\bc$ in every $d\ge2$ \cite{MSW}; at $\beta=\bc$ in $d=3$ we remove the logarithm. Together with
  Theorem~\ref{thm:main}, the zero-field relaxation time at criticality lies between $cL^{2}$ and $L^{C}$, on free and periodic
  boxes. (Some restriction on the field is needed here: a uniform field that grows suitably with $L$ keeps the gap bounded
  away from zero.)
\item On the ordered side $\beta=\bc+t$ (Theorem~\ref{thm:heated}), the same upper bounds hold with an extra factor
  $\exp[C(L/N(t))^2]$. Here $N(t)=t^{-\nu+o(1)}$, with $\nu$ the correlation-length exponent of the disordered phase, so
  mixing stays polynomial for $t\le L^{-1/\nu-\epsilon}$. This part rests on the ordered-phase results of \cite{GoelOrd}.
\item For the infinite-volume critical dynamics on $\Z^3$ in zero field, the law of the spins on any finite set converges to
  equilibrium at a polynomial rate, uniformly over initial configurations, and the equilibrium autocovariance of every bounded
  local observable decays polynomially (Corollary~\ref{cor:infinite}). Hu \cite{Hu} obtained polynomial decay of the spin
  autocorrelation in every $d\ge2$ under a finite-volume log-Sobolev inequality and a one-arm bound; in $d=3$ we give a direct
  proof by monotone coupling.
\end{itemize}
The block schemes we use are standard: the two-block entropy step is a quasi-factorization of entropy in the sense of
Cesi, Dai Pra--Paganoni--Posta and Caputo--Menz--Tetali \cite{Cesi,DPP,CMT}, the spectral version is Martinelli's
block-dynamics comparison \cite{Martinelli}, and the recursion over scales follows Martinelli--Olivieri and
Dyer--Sinclair--Vigoda--Weitz \cite{MO,DSVW}. The new ingredient is the three-dimensional critical input,
Theorem~\ref{thm:huang}, which makes the constant loss per scale uniform.

\subsection{Setting}
Let $\bc$ be the critical inverse temperature of the nearest-neighbour Ising model on $\Z^3$. For a finite $\Lambda\subset\Z^3$,
couplings $J=(J_{xy})$ on nearest-neighbour edges meeting $\Lambda$ with $0\le J_{xy}\le\bc$, a boundary condition
$\xi\in\{-1,+1\}^{\Z^3\setminus\Lambda}$ and a field $h\in\R^{\Lambda}$, let
\[
\mu(\sigma)=\mu^{\xi}_{\Lambda,J,h}(\sigma)\ \propto\
\exp\Big(\sum_{\{x,y\}\subset\Lambda}J_{xy}\sigma_x\sigma_y+\sum_{x\in\Lambda,\,y\notin\Lambda}J_{xy}\sigma_x\xi_y
+\sum_{x\in\Lambda}h_x\sigma_x\Big),\qquad \sigma\in\{-1,+1\}^{\Lambda}.
\]
Free boundary conditions correspond to $J_{xy}=0$ across $\partial\Lambda$. The periodic box $\mathbb T_L=(\Z/L\Z)^3$ is
treated in Section~\ref{sec:torus}. Heat-bath Glauber dynamics resamples, at rate one per site, the spin $\sigma_x$ from
its conditional law under $\mu$ given $\sigma_{\Lambda\setminus\{x\}}$. Its Dirichlet form is
$\mathcal E(f,f)=\sum_{x\in\Lambda}\mu\big[\Var_x(f)\big]$.

\begin{theorem}[Polynomial mixing at criticality]\label{thm:main}
There is $C<\infty$ such that for every $L\ge2$, every $\Lambda$ contained in a box of side $L$ or equal to $\mathbb T_L$,
every $J$ with $0\le J\le\bc$, every boundary condition $\xi$ and every field $h$:
\begin{enumerate}
\item $\gap(\Lambda,\xi,J,h)\ \ge\ L^{-C}$;
\item the modified log-Sobolev constant $\rho$ satisfies $\rho^{-1}\le L^{C}$, i.e.\
  $\Ent_\mu(f)\le L^{C}\,\mathcal E(f,\log f)$ for all $f>0$;
\item the total-variation mixing time from the worst initial state satisfies $\tmix\le L^{C}$.
\end{enumerate}
\end{theorem}
Here $\Lambda$ is nonempty and $\tmix=\tmix(1/4)$; Section~\ref{sec:tmix} bounds $\tmix(\delta)$ for every $\delta\in(0,1)$.

\subsection{Input from the three-dimensional critical point}
The only critical input for Theorem~\ref{thm:main} is a decoupling estimate of Huang \cite[Corollary~14.7, p.~86]{Huang}, proved there as part of the
construction of the three-dimensional Ising conformal field theory. For finite disjoint sets $B,D\subset\Z^3$ write
$\mu_{BD}$ for the joint law of $(\sigma_B,\sigma_D)$ and $\mu_B,\mu_D$ for its marginals.

\begin{theorem}[Huang {\cite[Cor.~14.7 and \S14.4.1]{Huang}}]\label{thm:huang}
For all $0<c_1\le C_1<\infty$ there is $K=K(c_1,C_1)<\infty$ with the following property. Let $\mu$ be the Ising measure on a
finite subgraph of $\Z^3$ with couplings $0\le J\le\bc$, arbitrary real fields, and arbitrary pins at sites outside $B\cup D$.
If $\operatorname{diam}B\le C_1\ell$ and $\operatorname{dist}(B,D)\ge c_1\ell$ for some $\ell\ge1$ (diameters and distances in
the $\ell^\infty$ metric; any other norm changes only the constants), then for all assignments $b,e$ of positive probability
\[
\Big|\log\frac{\mu_{BD}(b,e)}{\mu_B(b)\,\mu_D(e)}\Big|\ \le\ K .
\]
\end{theorem}

We use Theorem~\ref{thm:huang} exactly as stated, as a black box. For the reader's orientation: Huang first proves that on
the full critical lattice in zero field, the spin $\sigma$-fields of a cube $Q_s$ and of the exterior of $Q_R$, $R\ge C_0s$,
have joint density within $1\pm C\sqrt{A_R/A_s}$ of the product \cite[Thm.~14.5]{Huang}, where $A_s=\chi_s/s^3$ is Huang's
critical scale function (recalled in Section~\ref{sec:lower}); a ghost-spin argument based on the
inequality of Ding, Song and Sun, together with Griffiths' inequalities, transfers this to arbitrary fields, pins, weakened
bonds and subgraphs \cite[\S14.4.1, (14.12)--(14.13)]{Huang}; and a bounded cover by small patches gives the comparable-scale
form \cite[proof of Cor.~14.7]{Huang}. Because enlarging couplings only increases the bound, every $0\le J\le\bc$ is covered,
in particular every homogeneous $\beta\le\bc$.

\subsection{Strategy}
In two dimensions Lubetzky and Sly derived spatial mixing at $\bc$ from RSW crossing estimates for the random-cluster model
and used it to run a block-dynamics recursion. In three dimensions no crossing estimates of that kind are available, and a
union bound over a separating surface fails: the influence of the boundary on a single spin decays only like a small power of
$L$, while the surface has $\asymp L^2$ sites. Theorem~\ref{thm:huang} avoids this. It controls the \emph{joint} law of two whole
separated regions at once, at bounded cost, uniformly in everything else. Cutting a box into two overlapping halves, the two
regions outside the halves are separated by the overlap, so their joint law is within a constant factor of a product. This
gives a two-block factorization of entropy (or a two-block spectral bound) with a constant loss, and iterating over
$O(\log L)$ scales turns constant losses into a polynomial. We give two independent proofs of Theorem~\ref{thm:main}: an
entropy proof (Section~\ref{sec:mlsi}) and a spectral proof of part (1) for boxes (Section~\ref{sec:gap}).

\section{Entropy proof, including periodic boundary conditions}\label{sec:mlsi}

\subsection{Static input}
We use the following part of Huang's conditional odds estimate
\cite[Corollary~14.7, p.~86]{Huang}. Suppose $U,W$ are disjoint sets of
free spins in a finite subgraph of $\Z^3$ as in Theorem~\ref{thm:main}.
For fixed $b,B>0$, if $\operatorname{diam}_\infty U\le Bs$ and
$\operatorname{dist}_\infty(U,W)\ge bs$ for some $s\ge1$, then
\begin{equation}\label{eq:ent-input}
 \left|\log\frac{\mu(\sigma_U=u,\sigma_W=w)}
                    {\mu(\sigma_U=u)\mu(\sigma_W=w)}\right|
 \le K(b,B)
\end{equation}
for all assignments $u,w$ of positive probability. No separation from additional pins is
required. Indeed \cite[\S14.4.1, (14.12)--(14.13)]{Huang} compares the
cross ratios under arbitrary fields and pins with those from the
zero-field full critical lattice, allowing deletion or weakening of bonds.
Fields on a finite vertex set have finite support. The last sentence of
the corollary gives \eqref{eq:ent-input}. We pass from lattice subgraphs
to periodic geometry below.

\subsection{Separated remainders, including periodic boxes}\label{sec:torus}
Allow any subset $V$ of the original box or torus to remain free.
Each other site is pinned or removed by setting all its incident
couplings to zero. Pinning a site changes only the fields of its
neighbours. Keep a rectangular container for $V$, initially the
whole box or torus. A side is an interval, a full periodic coordinate,
or a contiguous arc in a periodic coordinate. We count lengths in sites.
All proper arcs used below have length at most $4L/5$.

If the maximum side length $\ell$ is at least $200$, split along a
longest direction. In an interval or arc take the first and last
$\lfloor\ell/4\rfloor$ layers as the two remainders $U,W$, retaining
only sites in $V$. In a full periodic direction take arcs of this
length starting at $0$ and $\lfloor\ell/2\rfloor$. The remainders are
separated in the ambient maximum metric by at least $\ell/6$, also
around the back of any proper arc since the unused part has length
at least $L/5$. Each of the two children $V\setminus U,V\setminus W$
fits in a container with the chosen side reduced to at most
$4\ell/5$. Empty remainders cause no difficulty since their layers then
contain no free sites. After at most three successive cuts on any branch
the maximum side has decreased to at most $4\ell/5$.

\begin{lemma}\label{lem:ent-density}
The joint law of $(\sigma_U,\sigma_W)$ has density between $e^{-K}$
and $e^K$ relative to the product of its marginals, for an absolute
constant $K$, including after any conditioning used above.
\end{lemma}
\begin{proof}
If either remainder is empty the density is one. In the lattice case
$\operatorname{diam}_\infty U\le\ell$ and
$\operatorname{dist}_\infty(U,W)\ge\ell-2\lfloor\ell/4\rfloor+1\ge\ell/2$,
so \eqref{eq:ent-input} applies with $s=\ell$, $b=1/2$ and $B=1$.
In the periodic case, partition the part of the rectangle containing $U$
into patches of side at most $a=\lfloor\ell/100\rfloor$, intersecting
each with $U$. The number of patches is bounded by an absolute constant.
For each nonempty patch $P$ draw a cube of radius $3a$ about a site of
$P$. It misses $W$ and lifts isomorphically to a lattice cube.
Fix any assignments on earlier patches. Write $S$ for the still free
sites of the outermost layer of this cube.

Given $\sigma_S$, the law of the interior is unchanged if we drop all
bonds from the cube to its exterior. Use \eqref{eq:ent-input} on this
free chart with all induced fields retained. Since $P$ has maximum-norm
diameter at most $a$ and its distance from $S$ is at least $2a$, we
may take $s=a$ and $K_0=K(1,1)$. Thus for any fixed patch assignment its conditional
probabilities under any two shell assignments have ratio at most
$e^{2K_0}$. An empty shell gives independence.
Averaging against the shell laws with and without the observation
$\sigma_W=w$ preserves this comparison by the nearest-neighbour Markov
property. Multiplication along the chain rule for the patch assignments
gives the assertion.
\end{proof}

\subsection{Entropy factorization and modified logarithmic Sobolev inequality}
Write $P_A f=\mu[f\mid\sigma_{V\setminus A}]$ and
$H_A(f)=\mu[f\log f]-\mu[(P_A f)\log(P_A f)]$ for $A\subseteq V$,
with $0\log0=0$. In particular $H_V(f)=\Ent_\mu(f)$.
We abbreviate singleton subscripts by the corresponding site.

\begin{proposition}\label{prop:ent-factor}
Uniformly over the measures of Theorem~\ref{thm:main}, for $f\ge0$,
\begin{equation}\label{eq:ent-factor}
 \Ent_\mu(f)\le A_L\sum_{i\in V} H_i(f),\qquad A_L=C(2+L)^C.
\end{equation}
\end{proposition}
\begin{proof}
For the remainders of Lemma~\ref{lem:ent-density} put
$R=V\setminus(U\cup W)$, $g=P_R f$, $\rho=\mu_{U,W}$ and
$\pi=\mu_U\otimes\mu_W$. For a joint law $\lambda$ write
$H^\lambda_{U\mid W}(g)$ for the expected entropy in $U$ given $W$.
Pointwise minimization on each fiber gives
\[
 H^\lambda_{U\mid W}(g)
  =\inf_{a=a(\sigma_W)>0}\lambda\big[g\log(g/a)-g+a\big],
\]
taking a limit on zero-mean fibers. Constant $a$ gives the formula
for full entropy. Since the integrand is nonnegative, replacing $\rho$
by $\pi$ or conversely costs at most $e^K$ for each of these functionals.
Product entropy tensorizes by the chain rule and convexity of entropy
in its argument. Indeed the entropy in $W$ of the $U$-average is at
most the $U$-average of the entropies in $W$ by joint convexity of
$x\log(x/y)-x+y$. Thus
\[
 \Ent_\rho(g)\le e^K\Ent_\pi(g)\le
 e^{2K}\big(H^\rho_{U\mid W}(g)+H^\rho_{W\mid U}(g)\big).
\]
By conditioning in stages,
\[
 H_V(f)=H_R(f)+\Ent_\rho(g),\qquad
 H_{V\setminus W}(f)=H_R(f)+H^\rho_{U\mid W}(g).
\]
Using also the latter identity with $U,W$ exchanged and $H_R(f)\ge0$ yields
\begin{equation}\label{eq:ent-two}
 H_V(f)\le e^{2K}\big(H_{V\setminus W}(f)+H_{V\setminus U}(f)\big).
\end{equation}

Apply the child bounds conditionally on each frozen remainder and
average. The single-site terms are exactly $H_i(f)$ after averaging,
since the other spins are all fixed in the single-site operation.
A site can occur in both children, so each generation costs at most
$2e^{2K}$.

At a leaf there are $n<200^3$ free sites. Let $\nu=\bigotimes_i\nu_i$
be the product law with the same fields, including all contributions
from pinned neighbours. The internal interaction has absolute value at
most $3\bc n$, so $e^{-6\bc n}\le d\mu/d\nu\le e^{6\bc n}$.
At a given site the free neighbours shift the field by at most $6\bc$,
so the conditional density relative to $\nu_i$ lies between
$e^{-12\bc}$ and $e^{12\bc}$. By the variational formula above,
product tensorization and the single-site comparison,
\[
 \Ent_\mu(f)\le e^{6\bc n}\Ent_\nu(f)
 \le e^{6\bc n}\sum_i\nu[\Ent_{\nu_i}(f)]
 \le e^{12\bc(n+1)}\sum_i H_i(f).
\]
In the last step we compared the single-site entropies at fixed
remaining spins and then used $d\nu/d\mu\le e^{6\bc n}$ to average.
This gives constant cost at every leaf. The recursion has depth
$O(\log(2+L))$, proving the proposition.
\end{proof}

For positive $f$ the generator $\mathcal L=\sum_i(P_i-I)$ satisfies
\[
 \mathcal E(f,\log f)=-\mu[(\mathcal L f)\log f]
 =\sum_i\mu\big[P_i(f\log f)-(P_i f)P_i(\log f)\big]
 \ge\sum_i H_i(f)\ge A_L^{-1}\Ent_\mu(f)
\]
by Jensen's inequality. Reversibility and differentiation give entropy
decay at rate at least $1/A_L$ for probability densities, including
initial densities with zeros by continuity. Expanding
\eqref{eq:ent-factor} at $1+\epsilon f$ to second order also gives
$\Var_\mu(f)\le A_L\mathcal E(f,f)$.

\begin{remark}[Logarithmic Sobolev inequality for bounded fields]\label{rem:lsi}
If $|h_i|\le H$, then $\Ent_\mu(f^2)\le 4\cosh^2(H+6\bc)\,A_L\mathcal E(f,f)$
for every real $f$. Indeed, for a two-point law $\pi=(p,1-p)$ with $0<p<1$
and $f=(u,v)\ne0$, the bound $\log x\le x-1$ and Cauchy--Schwarz give
\[
 \Ent_\pi(f^2)\le\frac{\Var_\pi(f^2)}{\pi[f^2]}
 =\Var_\pi(f)\frac{(u+v)^2}{pu^2+(1-p)v^2}
 \le\frac{\Var_\pi(f)}{p(1-p)} .
\]
Each single-site conditional field has absolute value at most $H+6\bc$,
including fixed neighbours. Hence $1/[p(1-p)]\le4\cosh^2(H+6\bc)$,
and \eqref{eq:ent-factor} applied to $f^2$ proves the claim.
\end{remark}

\subsection{Worst-start mixing with arbitrary fields}\label{sec:tmix}
The entropy of a point mass need not be uniformly bounded in the
external fields. Suppose $n=|V|\ge1$ and $0<\delta<1$. Run the chain
for $s=\log(2n/\delta)$ and condition on all clocks having rung.
The discarded probability is at most $\delta/2$. Fix a clock schedule
on this event. At the last update of $i$, conditional on all previous
updates, the probability of either sign $a$ is at most
$e^{12\bc}\pi_i(a)$, where $\pi_i(a)=e^{ah_i}/(2\cosh h_i)$.
Indeed the neighbouring spins shift the field by at most $6\bc$.
Here the fields include the contributions of all fixed spins.
Later updates leave that spin unchanged. Since the clocks are independent
of the update randomness, the same marginal bound holds after averaging
over the good schedules.

Write $\lambda$ for the resulting good-event law. Comparison with the
product field law gives
\[
 D(\lambda\Vert\mu)\le\lambda[-\log\mu]
 \le 6\bc n+e^{12\bc}\sum_i\sum_{a=\pm1}\pi_i(a)\log(1/\pi_i(a))
 \le C_1 n
\]
with $C_1\ge1$. Use fresh clocks and entropy decay for an additional
$A_L\log(2C_1 n/\delta^2)$ time units. Pinsker's inequality then gives
total variation distance at most $\delta/2$ from the good start.
Restoring the discarded schedules gives distance at most $\delta$.
This proves the claimed worst-start bound.

For the discrete chain with uniform site selection, take
$\lceil n\log(2n/\delta)\rceil$ preliminary steps. Since each $P_i$
is self-adjoint in $L^2(\mu)$, one step sends a density $f$ relative
to $\mu$ to $\frac1n\sum_i P_i f$. Convexity and
$\Ent_\mu(P_i f)=\Ent_\mu(f)-H_i(f)$ give entropy contraction by a
factor at most $1-1/(n A_L)$ per subsequent step.
\section{A second proof of the gap bound}\label{sec:gap}

This section gives a proof of Theorem~\ref{thm:main}(1) on rectangular boxes that is independent of the entropy argument.
The cases of arbitrary subsets $\Lambda$ and of periodic boxes follow from Section~\ref{sec:mlsi}. The proof uses
Theorem~\ref{thm:huang} only through the lower half of its density bound. The reduction in this section uses no
monotonicity: there is no coupling, censoring, or random-cluster representation, so fields of either sign cause no
difficulty. (Huang's proof of Theorem~\ref{thm:huang} itself uses Griffiths' inequalities and the Ding--Song--Sun
inequality \cite[\S14.4.1]{Huang}.)

Throughout, a \emph{box} is $\Lambda=\prod_{i=1}^3[a_i,a_i+s_i)\cap\Z^3$ with side lengths $s_i\ge1$, and
$\ell(\Lambda)=\max_i s_i$. Let $\mathcal M$ denote the class of all measures $\mu^{\xi}_{\Lambda,J,h}$ on boxes, with
$0\le J\le\bc$, arbitrary boundary condition and arbitrary field. If $B\subset\Lambda$ is a sub-box and
$\tau\in\{-1,+1\}^{\Lambda\setminus B}$, then $\mu(\,\cdot\mid\sigma_{\Lambda\setminus B}=\tau)$ is again in
$\mathcal M$, on $B$, with the boundary condition formed by $\tau$ and $\xi$ and with field $h|_B$. For
$A\subset\Lambda$ write $\mathcal F_A=\sigma(\sigma_A)$ and $\Var_A(f)=\Var_\mu(f\mid\sigma_{\Lambda\setminus A})$.
The boundary condition of $\mu\in\mathcal M$ pins only the finitely many spins of the outer vertex boundary, so
Theorem~\ref{thm:huang} applies to $\mu$ and to all its conditional measures, with no exceptional boundary conditions.

\begin{lemma}[Doeblin bound on maximal correlation]\label{lem:doeblin}
Let $X,Y$ take finitely many values, with joint law $p$ and marginals $p_X,p_Y$, and suppose
$p\ge e^{-K}\,p_X\otimes p_Y$ for some $K\ge0$. Then $\|\E[g(Y)\mid X]\|_2\le(1-e^{-K})\|g\|_2$ for every $g$ with
$\E g(Y)=0$. Consequently the maximal correlation of $\sigma(X)$ and $\sigma(Y)$ is at most $1-e^{-K}$.
\end{lemma}

\begin{proof}
If $K=0$ then $p=p_X\otimes p_Y$ and $\E[g(Y)\mid X]=\E g=0$. Let $K>0$ and $\theta=e^{-K}\in(0,1)$. The conditional law
satisfies $q(\cdot\mid x)\ge\theta p_Y$, so $q(\cdot\mid x)=\theta p_Y+(1-\theta)\tilde q(\cdot\mid x)$ for a probability
kernel $\tilde q$. Since $\E g=0$, $\E[g\mid X=x]=(1-\theta)m(x)$ with $m(x)=\int g\,d\tilde q(\cdot\mid x)$. By
Jensen, $m(x)^2\le\int g^2\,d\tilde q(\cdot\mid x)$, and averaging over $x$ with $\E_x q(\cdot\mid x)=p_Y$ gives
$\E_x\int g^2d\tilde q(\cdot\mid x)=(\E g^2-\theta\E g^2)/(1-\theta)=\E g^2$. Hence
$\|\E[g\mid X]\|_2^2=(1-\theta)^2\E[m^2]\le(1-\theta)^2\|g\|_2^2$. For the last claim, if $\phi(X)$ and $\psi(Y)$ are
centred and normalised then $\E[\phi\psi]=\E[\phi\,\E[\psi\mid X]]\le1-\theta$.
\end{proof}

\begin{lemma}[Two-block spectral bound]\label{lem:twoblock}
Let $\Lambda=B_1\cup B_2$, $U=\Lambda\setminus B_2$, $V=\Lambda\setminus B_1$, and let $\varkappa$ be the maximal correlation of
$\mathcal F_U$ and $\mathcal F_V$ under $\mu$. Then for every $f$,
\[
\mu\big[\Var_{B_1}(f)\big]+\mu\big[\Var_{B_2}(f)\big]\ \ge\ (1-\varkappa)\Var_\mu(f).
\]
\end{lemma}

\begin{proof}
Let $P_1=\E_\mu[\,\cdot\mid\mathcal F_V]$ and $P_2=\E_\mu[\,\cdot\mid\mathcal F_U]$. Since $\Lambda\setminus B_1=V$,
$\mu[\Var_{B_1}(f)]=\|f-P_1f\|_2^2$, and similarly for $B_2$. We may assume $\mu f=0$. Put $a=P_1f$, $b=P_2f$ and
$S=\|a\|^2+\|b\|^2=\langle f,a+b\rangle\le\|f\|\,\|a+b\|$. Since $a,b$ are centred and measurable with respect to
$\mathcal F_V$ and $\mathcal F_U$ respectively, $\langle a,b\rangle\le\varkappa\|a\|\|b\|$, so
$\|a+b\|^2\le S+2\varkappa\|a\|\|b\|\le(1+\varkappa)S$. Thus $S\le(1+\varkappa)\|f\|^2$ and
$\sum_i\|f-P_if\|^2=2\|f\|^2-S\ge(1-\varkappa)\|f\|^2$.
\end{proof}

\begin{lemma}[Block comparison]\label{lem:blockcomp}
In the setting of Lemma~\ref{lem:twoblock},
\[
\gap(\mu)\ \ge\ \frac{1-\varkappa}{2}\ \min_{i=1,2}\ \inf_{\tau}\ \gap\big(\mu(\,\cdot\mid\sigma_{\Lambda\setminus B_i}=\tau)\big).
\]
\end{lemma}

\begin{proof}
For each $\tau$ the conditional measure on $B_i$ has heat-bath Dirichlet form
$\sum_{x\in B_i}\mu[\Var_x(f)\mid\sigma_{\Lambda\setminus B_i}=\tau]$, with the same single-site variances as under $\mu$.
Hence $\Var_{B_i}(f)\le g_*^{-1}\sum_{x\in B_i}\mu[\Var_x(f)\mid\sigma_{\Lambda\setminus B_i}]$, where $g_*$ is the minimum
on the right of the claim. Integrate, sum over $i$, use Lemma~\ref{lem:twoblock}, and note that each site lies in at most
two blocks: $\Var_\mu(f)\le 2(1-\varkappa)^{-1}g_*^{-1}\mathcal E(f,f)$.
\end{proof}

\begin{lemma}[Small boxes, uniformly in the field]\label{lem:base}
For every $\mu\in\mathcal M$ on a box with $n$ sites, $\gap(\mu)\ge e^{-12\bc(n+1)}$.
\end{lemma}

\begin{proof}
Absorb the boundary interaction into the field, $\tilde h_x=h_x+\sum_{y\notin\Lambda}J_{xy}\xi_y$. Let
$\nu=\bigotimes_x\nu_x$ with $\nu_x(s)\propto e^{\tilde h_xs}$. Then $d\mu/d\nu=e^W/\nu(e^W)$ with
$W=\sum_{\{x,y\}\subset\Lambda}J_{xy}\sigma_x\sigma_y$ and $|W|\le3\bc n$, so $d\mu/d\nu\in[e^{-6\bc n},e^{6\bc n}]$. The
single-site conditional law of $\mu$ at $x$ differs from $\nu_x$ by the factor $e^{s\phi}$ with $|\phi|\le6\bc$, so its
density with respect to $\nu_x$ lies in $[e^{-12\bc},e^{12\bc}]$. Since $\Var_\pi(g)=\inf_c\pi[(g-c)^2]$, these density
bounds give $\Var^\mu_x(f)\ge e^{-12\bc}\Var^{\nu}_x(f)$ pointwise and $\Var_\nu(f)\ge e^{-6\bc n}\Var_\mu(f)$. The
product heat-bath dynamics for $\nu$ has gap $1$ (Efron--Stein). Therefore
$\mathcal E(f,f)\ge e^{-12\bc}\mu\big[\sum_x\Var^\nu_x(f)\big]\ge e^{-12\bc-6\bc n}\nu\big[\sum_x\Var^\nu_x(f)\big]
\ge e^{-12\bc-6\bc n}\Var_\nu(f)\ge e^{-12\bc(n+1)}\Var_\mu(f)$.
\end{proof}

\begin{proof}[Spectral proof of Theorem~\ref{thm:main}(1) for boxes]
Apply Theorem~\ref{thm:huang} with $c_1=1/3$ and $C_1=\sqrt3$ to obtain $K$, and set $L_0=8$ and $\varepsilon=e^{-K}$.

\emph{One step.} Let $\mu\in\mathcal M$ live on a box $\Lambda$ whose longest side $s=s_1>L_0$ points along the first axis.
Put $B_1=[a_1,a_1+\lceil 2s/3\rceil)\times\prod_{i\ge2}[a_i,a_i+s_i)$ and
$B_2=[a_1+\lfloor s/3\rfloor,a_1+s)\times\prod_{i\ge2}[a_i,a_i+s_i)$. Then $U=\Lambda\setminus B_2$ and $V=\Lambda\setminus B_1$
are boxes with $\operatorname{diam}U\le\sqrt3\,s$ and $\operatorname{dist}(U,V)\ge\lceil2s/3\rceil-\lfloor s/3\rfloor\ge s/3$.
These bounds hold for the Euclidean metric and, a fortiori, for $|\cdot|_\infty$, since $\operatorname{diam}_\infty U\le s$
and the first coordinates of $U$ and $V$ are at least $s/3$ apart. So Theorem~\ref{thm:huang} applies with $C_1=\sqrt3$,
$c_1=1/3$ in either metric.
Theorem~\ref{thm:huang} with $\ell=s$ gives $\mu_{UV}\ge e^{-K}\mu_U\otimes\mu_V$. So $\varkappa\le1-\varepsilon$ by
Lemma~\ref{lem:doeblin}, and Lemma~\ref{lem:blockcomp} gives
$\gap(\mu)\ge(\varepsilon/2)\min_{i,\tau}\gap(\mu(\cdot\mid\sigma_{\Lambda\setminus B_i}=\tau))$. Each $B_i$ is a box with the
sides of $\Lambda$ except that the first becomes $\le\lceil2s/3\rceil\le3s/4$, since $s\ge8$.

\emph{Iteration.} Apply the step to each block whose longest side exceeds $L_0$. Along any chain of nested blocks, side $i$
is shortened at most $\max\{0,\lceil\log_{4/3}(s_i/L_0)\rceil\}$ times, so the depth is at most
$D\le3\big(\log_{4/3}\max\{1,\ell/L_0\}+1\big)$. The final blocks have at most $L_0^3$ sites, so Lemma~\ref{lem:base} bounds
their gaps below by $g_0=e^{-12\bc(L_0^3+1)}$, uniformly in boundary conditions and fields. Hence, with
$a=3\log(2/\varepsilon)/\log(4/3)$,
\[
\gap(\mu)\ \ge\ g_0(\varepsilon/2)^D\ \ge\ g_0(\varepsilon/2)^3\max\{1,\ell/L_0\}^{-a}\ \ge\ g_0(\varepsilon/2)^3\,\ell^{-a},
\]
which is $\ge\ell^{-C}$ for all $\ell\ge2$, with $C=a+\log_2\!\big(g_0^{-1}(2/\varepsilon)^3\big)$.
\end{proof}

\begin{remark}\label{rem:gap-scope}
The argument uses neither the upper half of Theorem~\ref{thm:huang} nor any property of the field. Periodic boxes are not
subgraphs of $\Z^3$ and are treated in Section~\ref{sec:torus}. For a mixing time that is uniform in the field, condition on
the clock schedule. Once every site has rung, the law of the configuration has density at most
$\prod_x\sup_\eta\mu(\sigma_x\mid\eta)/\inf_\eta\mu(\sigma_x\mid\eta)\le e^{24\bc n}$ with respect to $\mu$. This follows
from the chain rule $\mu(\sigma)=\prod_x\mu(\sigma_x\mid\sigma_{\text{earlier}})$ in last-update order, together with
$\sup_\eta\mu(s\mid\eta)/\inf_\eta\mu(s\mid\eta)\le e^{24\bc}$ for every field. (The constant is $24$: the neighbour sum
ranges over $[-6,6]$, and when the field opposes $s$ the ratio tends to $e^{2\cdot12\bc}$. Any constant here changes only
$C$.) The $L^2$ contraction from this warm start
then gives $\tmix\le\gap^{-1}(12\bc n+\log8)+\log(8n)\le L^{C}$; by time $\log(8n)$ some site has not rung with
probability at most $ne^{-\log(8n)}=1/8$, for every $n\ge1$.
\end{remark}
\section{A lower bound on the relaxation time}\label{sec:lower}

The polynomial in Theorem~\ref{thm:main} cannot be smaller than $R^2$. Masaoka, Soejima and Watanabe~\cite{MSW} prove
$\gap\le C(\log L/L)^2$ on periodic boxes, for every $\beta\ge\bc$ in every dimension $d\ge2$, by the mechanism of Gosset and
Huang~\cite{GH}: a spectral gap forces correlations of well separated observables to decay, and at criticality they do not.
We remove the logarithm only at $\beta=\bc$ in $d=3$, on free cubes here and on periodic boxes in
Section~\ref{sec:lower-torus}. The input is a pair of correlated block sums: two block sums, at distance comparable to their
size, whose correlation is bounded away from zero; Huang's two-point estimates provide it. This does not determine the dynamical exponent, since the power in
Theorem~\ref{thm:main} is not computed.

\begin{theorem}\label{thm:lower}
Let $Q_R=[-R,R]^3\cap\Z^3$ with free boundary condition, all couplings equal to $\bc$ and zero field. There is $C<\infty$
such that $\gap(Q_R)\le C/R^2$ for all $R\ge1$.
\end{theorem}

\paragraph{Inputs.}
Let $G(z)=\langle\sigma_0\sigma_z\rangle$ be the infinite-volume critical pair, $\chi_r=\sum_{z\in Q_r}G(z)$ and
$A_r=\chi_r/r^3$ \cite[(1.3)]{Huang}. Cubes and distances between lattice points use $|\cdot|_\infty$. For the free measure on
$Q_R$ write $G_R(x,y)=\langle\sigma_x\sigma_y\rangle_{Q_R}$.
\begin{itemize}
\item[(G1)] $G(z)\asymp A_r$ uniformly for $|z|_\infty=r\ge1$ \cite[Thm.~4.7, (4.20)]{Huang}.
\item[(G2)] $0\le G(x-y)-G_R(x,y)\le C_3A_R$ for $x,y\in Q_{R/2}$ \cite[Lemma~4.8, (4.25)]{Huang}.
\item[(G3)] There are $1<p_-<p_+<3/2$ and $c,C$ such that $c(L/r)^{p_-}\le A_r/A_L\le C(L/r)^{p_+}$ for $1\le r\le L$
  \cite[\S7.3.3, (7.12)]{Huang}. In particular $A_{2r}\asymp A_r$, and more generally $A_s\asymp A_r$ for
  $r\le s\le Kr$, with constants depending on $K$.
\end{itemize}

\begin{lemma}[A correlated pair]\label{lem:corrpair}
There are $\delta\in(0,1/20]$, $c_0>0$ and $R_0$ with the following property. For $R\ge R_0$ put $m=\lfloor\delta R\rfloor$,
$A=[0,m-1]^3\cap\Z^3$, $B=A+3m\,e_1$, $U=\sum_{x\in A}\sigma_x$ and $V=\sum_{y\in B}\sigma_y$. Then $A,B\subset Q_{R/2}$,
the graph distance from $A$ to $B$ is at least $2m+1$, and under the free measure $\mu$ on $Q_R$ we have
$\E_\mu U=\E_\mu V=0$ and $\operatorname{Corr}(U,V)\ge c_0$.
\end{lemma}

\begin{proof}
Since $4m\le R/5$, both cubes lie in $Q_{R/2}$. For $x\in A$ and $y\in B$ the first coordinates differ by between $2m+1$
and $4m-1$, and the others by at most $m-1$. So $2m+1\le|x-y|_\infty\le4m-1$, which also gives the distance claim. The means
vanish by spin-flip symmetry.

\emph{Covariance.} By (G1) and the left inequality of (G3) with $L=4m$, $G(x-y)\ge cA_{|x-y|_\infty}\ge c'A_{4m}$. The
right inequality of (G3) with $L=4m$, $r=m$ gives $A_{4m}\ge C^{-1}4^{-p_+}A_m$, so $G(x-y)\ge c_1A_m$. The left
inequality with $L=R$, $r=m$ gives $A_R\le c^{-1}(m/R)^{p_-}A_m\le c^{-1}\delta^{p_-}A_m$. Fix $\delta$ so small that
$C_3c^{-1}\delta^{p_-}\le c_1/2$. Then (G2) gives
$\operatorname{Cov}(U,V)=\sum_{x\in A,y\in B}G_R(x,y)\ge|A||B|\,(c_1A_m-C_3A_R)\ge\tfrac{c_1}2\,m^6A_m$.

\emph{Variances.} By the left inequality of (G2) (Griffiths), and since $x-x'\in Q_{m-1}$ for $x,x'\in A$,
$\Var(U)=\sum_{x,x'\in A}G_R(x,x')\le|A|\,\chi_{m-1}\le m^3\chi_m=m^6A_m$, and likewise for $V$. Hence
$\operatorname{Corr}(U,V)\ge c_1/2=:c_0$.
\end{proof}

\paragraph{Layer projections.}
Let $\mu$ be the free measure on $Q_R$. For $x\in Q_R$ let $E_x=\E_\mu[\,\cdot\mid\sigma_{Q_R\setminus\{x\}}]$. These are
orthogonal projections on $L^2(\mu)$ with $E_x1=1$. The heat-bath generator is $-\sum_x(I-E_x)$, its Dirichlet form is
$\mathcal E(f,f)=\sum_x\|(I-E_x)f\|_2^2$, and $\gamma=\gap(Q_R)$ satisfies $\gamma\|f\|_2^2\le\mathcal E(f,f)$ for
$f\perp1$. Testing $f=\sigma_0$ gives $\gamma\le1$. If $x$ and $y$ are not adjacent, then $E_xE_y=E_yE_x$. A \emph{layer} is
a product $\Pi_S=\prod_{x\in S}E_x$ over a set $S$ of pairwise non-adjacent sites; it is again an orthogonal projection.
Let $\Pi_e,\Pi_o$ be the layers of even and odd sites, let $\mathrm{DL}=\Pi_o\Pi_e$, and let
$\mathcal Q=\mathrm{DL}^*\mathrm{DL}=\Pi_e\Pi_o\Pi_e$. Thus $\mathcal Q^j$ is a product of $3j$ layers.

For a function $H$ write $\operatorname{supp}H$ for the smallest set $S$ such that $H$ is $\sigma(\sigma_S)$-measurable, and
$S^{+j}$ for the closed graph $j$-neighbourhood of $S$.

\begin{lemma}[Light cone]\label{lem:lightcone}
Let $\operatorname{supp}U\subset A$ and $\operatorname{supp}V\subset B$, and let $W=\Pi_{S_m}\cdots\Pi_{S_1}$ be a product of
$m$ layers. If the graph distance from $A$ to $B$ is at least $m$, then $\langle U,WV\rangle_\mu=\E_\mu[UV]$.
\end{lemma}

This is the classical counterpart of the light-cone step of Gosset and Huang~\cite{GH}.

\begin{proof}
Let $\operatorname{supp}H\subset S$. If $x\notin S$, then $E_xH=H$. If $x\in S$, then by the Markov property
$E_xH(\sigma)=\sum_{s=\pm1}H(\sigma^{x\to s})\,\mu(\sigma_x=s\mid\sigma_{N(x)})$, so $\operatorname{supp}E_xH\subset
S\cup N(x)$. For a layer $\Pi_C$ this gives $\Pi_CH=\Pi_{C\cap S}\Pi_{C\setminus S}H=\Pi_{C\cap S}H$ and
$\operatorname{supp}\Pi_CH\subset S^{+1}$. If moreover $S\cap A=\varnothing$, then $\Pi_{C\cap S}$ is a product of commuting
orthogonal projections, hence self-adjoint, and it fixes $U$. So
\[
\langle U,\Pi_CH\rangle=\langle U,\Pi_{C\cap S}H\rangle=\langle\Pi_{C\cap S}U,H\rangle=\langle U,H\rangle.
\]
Put $H_0=V$ and $H_j=\Pi_{S_j}H_{j-1}$, so that $\operatorname{supp}H_j\subset B^{+j}$. For $j=m,\dots,1$ the set
$B^{+(j-1)}$ misses $A$, because $j-1<m$. Hence $\langle U,H_j\rangle=\langle U,H_{j-1}\rangle$ for each $j$, and
$\langle U,WV\rangle=\langle U,H_m\rangle=\langle U,V\rangle$.
\end{proof}

\begin{lemma}[Detectability]\label{lem:DL}
For $f\perp1$, $\|\mathrm{DL}\,f\|_2^2\le(1+\gamma/36)^{-1}\|f\|_2^2$. Consequently $\mathcal Q$ is self-adjoint, preserves
$1^\perp$, and its spectrum on $1^\perp$ lies in $[0,1-d]$ with $d=\gamma/(36+\gamma)$.
\end{lemma}

This is the classical form of the detectability lemma of Aharonov, Arad, Landau and Vazirani~\cite{AALV}. We include a short
self-contained proof in the spirit of Anshu, Arad and Vidick~\cite{AAV}.

\begin{proof}
List the sites as $x_1,\dots,x_n$, all even sites before all odd ones. Put $f_0=f$, $f_j=E_{x_j}f_{j-1}$ and
$d_j=\|f_j-f_{j-1}\|_2$, so that $f_n=\mathrm{DL}\,f$. Each step is an orthogonal projection, so
$\|f_{j-1}\|^2=\|f_j\|^2+d_j^2$ and $\sum_jd_j^2=\|f\|^2-\|f_n\|^2$. Fix $i$. Then $(I-E_{x_i})f_i=0$. For $j>i$, if
$E_{x_j}$ commutes with $E_{x_i}$, then $\|(I-E_{x_i})f_j\|=\|E_{x_j}(I-E_{x_i})f_{j-1}\|\le\|(I-E_{x_i})f_{j-1}\|$.
Otherwise $\|(I-E_{x_i})f_j\|\le\|(I-E_{x_i})f_{j-1}\|+d_j$. A non-commuting pair with $j>i$ has $x_j$ adjacent to $x_i$,
and $x_i$ has at most $6$ neighbours. So, by Cauchy--Schwarz,
\[
\|(I-E_{x_i})f_n\|^2\le\Big(\sum_{j>i,\;x_j\sim x_i}d_j\Big)^2\le6\sum_{j>i,\;x_j\sim x_i}d_j^2 .
\]
Each $j$ is adjacent to at most $6$ sites $x_i$. Summing over $i$ gives
$\mathcal E(f_n,f_n)\le36\sum_jd_j^2=36(\|f\|^2-\|f_n\|^2)$. Each $E_x$ preserves means, so $f_n\perp1$ and
$\gamma\|f_n\|^2\le\mathcal E(f_n,f_n)$. Rearranging gives the bound. Finally
$\langle f,\mathcal Qf\rangle=\|\mathrm{DL}\,f\|^2\le(1-d)\|f\|^2$ on $1^\perp$, $\mathcal Q\ge0$ is self-adjoint, and
$\mathcal Q1=1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lower}]
Since $\gamma\le1$, it suffices to treat $R\ge R_0$ with $\delta R_0\ge4$. Take $\delta,m,A,B,U,V$ from
Lemma~\ref{lem:corrpair} and put $k=\lfloor m/2\rfloor\ge1$. For $0\le j\le k$, $\mathcal Q^j$ is a product of
$3j\le3m/2<2m+1$ layers, so Lemma~\ref{lem:lightcone} gives $\langle U,\mathcal Q^jV\rangle=\E[UV]$. Let
\[
q(\lambda)=\frac{T_k\big(2\lambda/(1-d)-1\big)}{T_k\big((1+d)/(1-d)\big)},
\]
where $T_k$ is the Chebyshev polynomial of degree $k$. Then $q(1)=1$, so writing $q(\lambda)=\sum_{j\le k}a_j\lambda^j$
we have $\sum_ja_j=1$ and $\langle U,q(\mathcal Q)V\rangle=\E[UV]$. On $[0,1-d]$ the numerator is at most $1$ in
absolute value. Since $\operatorname{arcosh}\frac{1+d}{1-d}=2\operatorname{artanh}\sqrt d\ge2\sqrt d$, the denominator is
at least $\frac12e^{2k\sqrt d}$. As $U,V\perp1$, Lemma~\ref{lem:DL} and the spectral theorem give
\[
c_0\le\operatorname{Corr}(U,V)=\frac{\langle U,q(\mathcal Q)V\rangle}{\|U\|\,\|V\|}\le2e^{-2k\sqrt d}.
\]
Hence $d\le\log^2(2/c_0)/(4k^2)$. Since $\gamma\le1$, $d\ge\gamma/37$, and $k\ge\delta R/4$. So
$\gamma\le37\log^2(2/c_0)/(4k^2)\le C/R^2$.
\end{proof}

\begin{remark}
(a) Lemmas~\ref{lem:lightcone} and~\ref{lem:DL} hold for every boundary condition and field. So the argument applies to
any boundary condition for which the \emph{centred} block sums $U-\E U$, $V-\E V$ at scale $R$ have correlation bounded
below; for boundary conditions without spin-flip symmetry the centring is needed.

(b) Using a single block sum as a test function gives less. With $U,V$ from Lemma~\ref{lem:corrpair},
$\mathcal E(U,U)=\sum_{x\in A}\|(I-E_x)\sigma_x\|_2^2\le m^3$, while the proof of that lemma gives
$\Var(U)\ge\operatorname{Cov}(U,V)^2/\Var(V)\ge(c_1/2)^2m^6A_m$. Since $A_m\ge cA_R$ by (G3) and $m\ge\delta R/2$, this gives
$\gap\le C/(m^3A_m)\le C/(R^3A_R)$. By (G3) with $r=1$, $L=R$, the quantity $1/(R^3A_R)$ lies between $cR^{-(3-p_-)}$ and
$CR^{-(3-p_+)}$, and both exponents lie in $(3/2,2)$, so this is weaker than Theorem~\ref{thm:lower}. If
$A_R=R^{-2\Delta+o(1)}$, it reads $R^{-(3-2\Delta)+o(1)}$.
\end{remark}
\subsection{Periodic boxes}\label{sec:lower-torus}

\begin{corollary}\label{cor:lower-torus}
At zero field and uniform critical coupling, the rate-one-per-site
heat-bath dynamics on $\mathbb T_L$ satisfies
$\gap(\mathbb T_L)\le C/L^2$ for every integer $L\ge1$.
\end{corollary}

\begin{proof}
For large $L$, embed $Q_R$ with $R=\lfloor L/5\rfloor$ in the torus.
Use $m,A,B,U,V$ from Lemma~\ref{lem:corrpair}. Write $\mu_0$ for the
free law on $Q_R$ and $\mu_T$ for the periodic law. Both block sums
are centred under either law. Adding the exterior vertices and bonds
gives $\mu_T[UV]\ge\mu_0[UV]$ by the Griffiths inequalities.
Indeed, start with the other vertices isolated. The derivative of a
pair expectation in any bond strength is the covariance of two spin
products. For independent copies $\sigma,\tau$ and products $f,g$,
twice this covariance is the expectation of
$(f(\sigma)-f(\tau))(g(\sigma)-g(\tau))$. Given $\eta_i=\sigma_i\tau_i$,
this integrand equals $(1-f(\eta))(1-g(\eta))f(\sigma)g(\sigma)$.
The conditional spin law has zero field and ferromagnetic bonds
$J_{ij}(1+\eta_i\eta_j)$. Its spin products have nonnegative means
by expanding each bond exponential into its hyperbolic cosine and
spin product times its hyperbolic sine, then summing over spins.

Let $S=Q_R\setminus Q_{R-1}$. Given the spins on $S$, the two laws
agree on the interior, since all bonds leaving the chart meet $S$.
In the free chart each of $A,B$ has diameter at most $\sqrt{3}\,m$
and lies in $Q_{R/2}$, at distance at least $R/2\ge m$ from $S$.
Apply Theorem~\ref{thm:huang} to $A,S$ with $\ell=m$, $C_1=2$ and
$c_1=1$. It gives $\mu_0[U^2\mid\sigma_S]\le e^K\mu_0[U^2]$ for
every shell assignment, with $K=K(1,2)$. Averaging over the periodic
shell law gives $\mu_T[U^2]\le e^K\mu_0[U^2]$. The same argument
applies to $V$, whence $\operatorname{Corr}_{\mu_T}(U,V)\ge e^{-K}c_0$.

A greedy colouring uses at most seven colours, including for odd $L$.
Take $\mathrm{DL}$ to be the product of these layers in a fixed order
on $L^2(\mu_T)$. The support argument of Lemma~\ref{lem:lightcone}
uses only the nearest-neighbour Markov property and independence of
the colour classes as vertex sets. In the proof of Lemma~\ref{lem:DL}
each site still has at most six noncommuting neighbours in the list.
Thus both estimates apply, with $d=\gamma/(36+\gamma)$ and
$\gamma=\gap(\mathbb T_L)$.
The graph distance of $A,B$ is still at least $2m+1$, since their
first-coordinate differences are at most $4m-1<L/2$. With
$k=\lfloor m/8\rfloor$, each power $(\mathrm{DL}^*\mathrm{DL})^j$
for $0\le j\le k$ has at most $14j<2m+1$ layers. Lemma~\ref{lem:lightcone}
and the same Chebyshev polynomial as in Theorem~\ref{thm:lower}
therefore give $e^{-K}c_0\le 2\exp(-2k\sqrt d)$. Since $k\asymp L$
and $\gamma\le1$ by the single-spin test, the claim follows.
Indeed, at every $L$ a single spin has variance one by symmetry
and Dirichlet form at most one. Increasing $C$ thus covers bounded
$L$, including $L=1,2$ whether loops and parallel bonds are kept
or suppressed.
\end{proof}
\section{Upper bounds on the ordered side}\label{sec:heated}

Write $G_\beta(z)$ for the zero-field infinite-volume free two-point
function of the homogeneous cubic ferromagnet, and put
\[
 a_j=j^{-3}\sum_{|z|_\infty\le j} G_{\bc}(z),\qquad
 N(t)=\min\{j\ge1:\ \max_{|z|_\infty=j}
       (G_{\bc+t}(z)-G_{\bc}(z))\ge \delta_0 a_j\}.
\]
Here $\delta_0>0$ is a sufficiently small fixed tolerance. This is the
first excess scale of \cite[Definition~2.2, p.~4]{GoelOrd}. It measures the
onset of a detectable increase in the two-point function.
We use $\nu=1/(3-E)$, where $E$ is the least positive even scaling
dimension in the critical theory, in the notation of \cite{GoelOrd};
this is the correlation-length exponent of the disordered phase, and the
ordered-side exponent is not needed. Theorem~\ref{thm:heated}, including
the scale claim $N(t)=t^{-\nu+o(1)}$, rests on \cite{GoelOrd}: its
Theorem~2.5(iv), Corollary~2.3, Proposition~2.10 and Theorem~1.1(i).

\begin{theorem}[Near-critical upper bound]\label{thm:heated}
There are $C<\infty$ and $t_0>0$ such that for $0<t<t_0$ and
$0\le J_{xy}\le\bc+t$, all bounds of Theorem~\ref{thm:main} on
the inverse gap, inverse modified logarithmic Sobolev constant and
mixing time hold with upper bound
\[
 C(2+L)^C \exp\!\left[C\big(L/N(t)\big)^2\right].
\]
The same bound holds for the entropy factorization constant.
Here $N(t)=t^{-\nu+o(1)}$ as $t\downarrow0$.
\end{theorem}

\begin{proof}
Theorem~2.5(iv) of \cite[p.~6]{GoelOrd} supplies the following
finite-volume estimate for $\beta=\bc+t$. For any lattice subgraph
with all couplings in $[0,\beta]$, arbitrary fields of finite support
and further pins, the absolute log density of the joint law of spins
on disjoint sets $P,S$ relative to the product of its marginals is
bounded by a constant if
\[
 \operatorname{diam}_\infty P\le s,\quad
 \operatorname{dist}_\infty(P,S)\ge s,\quad
 1\le s\le c_*N(t).
\]
Here $c_*>0$ is fixed. The estimate applies after any additional
conditioning at sites outside $P,S$.

Use the two remainders $U,W$ of the entropy proof at longest side
$\ell\ge200$. Let $F$ consist of the free sites in the two end
layers of $U$ along the cut direction. Every edge in the current
rectangle from $U$ to its complement starts in $F$. Thus given
$\sigma_F$, the spins on $U\setminus F$ are independent of $\sigma_W$.
In particular the joint-to-product density for $U,W$ is exactly the
one for $F,W$ evaluated at the restricted assignment.

Take $a=\lfloor\min(\ell,c_*N(t))/100\rfloor$, decreasing $t_0$ so
that $c_*N(t)\ge200$. Partition each end layer into squares of
side at most $a$, intersected with $F$. There are at most
$C(1+(\ell/N(t))^2)$ patches. For each nonempty patch, with all
earlier patches fixed, apply the preceding estimate at $s=a$
to the patch and the shell at radius $3a$ about a site in the
patch. This free chart misses $W$, lifts to the lattice in periodic
geometry, and permits comparison for any two shell assignments,
exactly as in Lemma~\ref{lem:ent-density}. The chain rule gives
log cost at most $C(1+(\ell/N(t))^2)$ for the full pair of
remainders. The square of the scale ratio comes from covering only
the two end layers.

Apply \eqref{eq:ent-two} with this cost at each generation.
Along a branch the sum of $\ell^2$ is at most $C L^2$, since the
maximum side decreases by a factor at most $4/5$ every three
cuts. Summing the constant costs takes $O(\log(2+L))$. The terminal
product comparison and the bound after all clocks have rung still
hold with $\bc+t_0$ in place of $\bc$. This proves the finite-volume
claim.

For the scale assertion, \cite[Proposition~2.10, p.~9]{GoelOrd} gives
$N(t)\ge t^{-\nu+\epsilon}$ for every fixed $\epsilon>0$ and
sufficiently small $t$. Indeed one may first take a smaller tolerance
depending on $\epsilon$, since increasing the tolerance only increases
the first excess scale. Conversely, by \cite[Theorem~1.1(i),
Corollary~2.3 and (1.4)]{GoelOrd},
\[
 t^{2\nu\Delta+o(1)}=m_+(\bc+t)^2\le C a_{N(t)}
 = N(t)^{-2\Delta+o(1)}
\]
with $\Delta>0$ the spin dimension. Taking logarithms proves
$\log N(t)/\log(1/t)\to\nu$.
\end{proof}

In particular, the time bound is polynomial whenever
$L/N(t)=O(\sqrt{\log(2+L)})$, including throughout
$0<t\le L^{-1/\nu-\epsilon}$ for any fixed $\epsilon>0$ and large $L$.
Along $t=L^{-a}$ with $0<a<1/\nu$, the logarithm of the upper bound
is at most $L^{2-2a\nu+o(1)}$. The exponent statement alone does
not put the marginal scale $t=L^{-1/\nu}$ in the polynomial regime.
No comparison up to constants of $N(t)$ with the ordered-phase
exponential correlation length is used.
\section{Further results}\label{sec:further}

\subsection{Swendsen--Wang dynamics at the critical point}
Guo and Jerrum \cite{GJ} proved that the Swendsen--Wang dynamics of the zero-field ferromagnetic Ising model mixes in polynomial
time on every finite graph and at every temperature. Theorem~\ref{thm:main} gives a short alternative proof at $0\le\beta\le\bc$
on the cubic lattice, through Ullrich's comparison; we record it for completeness. Let $G$ be either the free box $\Lambda_L=\{1,\dots,L\}^3$ with its nearest-neighbour edges or the torus $\mathbb T_L$,
so that every vertex has degree at most $\Delta=6$ and $N=L^3$. Let $P_{\mathrm{SW}}$ be the Swendsen--Wang chain for the
Ising model ($q=2$) at inverse temperature $0\le\beta\le\bc$ in zero field on $G$, and $P_{\mathrm{HB}}$ the discrete-time
heat-bath chain that updates one uniformly chosen site per step; its spectral gap is $\lambda(P_{\mathrm{HB}})=\gap/N$,
where $\gap$ is the continuous-time gap of Theorem~\ref{thm:main}. (Ullrich's comparison is stated for simple graphs; for
$L=2$, where $\mathbb T_2$ has parallel edges, the bound below holds after enlarging $C$, because the state space is finite and
$\beta$ ranges over a compact interval.)

\begin{remark}[Swendsen--Wang, after \cite{GJ}]\label{rem:sw}
There is $C<\infty$ such that $\lambda(P_{\mathrm{SW}})\ge L^{-C}$ for all $L\ge2$ and all $0\le\beta\le\bc$, on both $\Lambda_L$
(free boundary) and $\mathbb T_L$. Consequently the Swendsen--Wang chain mixes in at most $L^{C'}$ steps from any initial state.
\end{remark}

\begin{proof}
On a graph of maximum degree $\Delta$, Ullrich \cite[Theorem~1]{Ullrich} gives
$\lambda(P_{\mathrm{SW}})\ge c_{\mathrm{SW}}\,\lambda(P_{\mathrm{HB}})$ with
$c_{\mathrm{SW}}=\frac{1}{2q^{2}}\,(q\,e^{2\beta_{\mathrm P}})^{-4\Delta}$, where Ullrich's Potts weight is
$e^{\beta_{\mathrm P}\mathbf 1\{\sigma_u=\sigma_v\}}$; the Ising model at inverse temperature $\beta$ in our normalisation is the
$q=2$ Potts model at $\beta_{\mathrm P}=2\beta$. For $q=2$, $\Delta=6$ and $\beta\le\bc$ the constant is at least
$\frac18(2e^{4\bc})^{-24}>0$. With $N=L^3$ and Theorem~\ref{thm:main}(1) (applied with free boundary condition, resp.\ on
$\mathbb T_L$), $\lambda(P_{\mathrm{SW}})\ge \frac18(2e^{4\bc})^{-24}L^{-3}L^{-C}$.
For the mixing time, write $P_{\mathrm{SW}}=TT^{*}$, where, in the Edwards--Sokal coupling of spins and bonds, $T^{*}$ maps a
function of the spins to its conditional expectation given the bonds and $T$ maps a function of the bonds to its conditional
expectation given the spins. Hence $P_{\mathrm{SW}}$ is self-adjoint and positive semidefinite, its spectrum lies in $[0,1]$, and
the standard bound $\tmix(\varepsilon)\le\lambda(P_{\mathrm{SW}})^{-1}\big(\tfrac12\log(1/\pi_{\min})+\log(1/\varepsilon)\big)$
applies. At zero field and $0\le\beta\le\bc$, $\log(1/\pi_{\min})\le L^{3}\log2+6\bc L^{3}=O(L^{3})$.
\end{proof}

\subsection{Infinite-volume dynamics}\label{sec:infinite}

Let $\mu$ be the unique infinite-volume critical Gibbs measure on $\Z^3$
at zero field \cite[Theorem~1.2 and Corollary~1.5]{ADS}. Write $P_t$
for the rate-one-per-site heat-bath semigroup and $\sigma(t)$ for its
spin configuration. Choose $\eta>0$ so that the entropy factorization
constant in \eqref{eq:ent-factor} on $Q_r$ is at most $Cr^\eta$ for
$r\ge2$, uniformly in the boundary condition. Use $p_-$ from
\cite[p.~54, (7.12)]{Huang} and set $b=p_-/(2\eta)$.

\begin{corollary}\label{cor:infinite}
For every finite $S\subset\Z^3$ and $t\ge2$,
\[
 \sup_\xi \left\|\operatorname{Law}_\xi(\sigma_S(t))-\mu_S\right\|_{\mathrm{TV}}
 \le C |S|\left(\frac{\log t}{t}\right)^b ,
\]
where $\xi$ ranges over all initial configurations and $\mu_S$ is the
marginal on $S$. For any bounded real function $f$ of the spins on $S$,
\[
 0\le \operatorname{Cov}_\mu(f,P_t f)
 \le C\|f\|_\infty^2 |S|^2\left(\frac{\log t}{t}\right)^{2b}.
\]
\end{corollary}

This recovers and extends the polynomial spin-autocorrelation conclusion
of \cite[Theorem~1.1]{Hu} for heat-bath dynamics in dimension three.
We give a direct argument.

\begin{proof}
Use the usual graphical construction of the infinite-volume process
(see \cite[Chapter~I]{Liggett} for the general theory). At each ring
of independent rate-one Poisson clocks, set the spin to plus if a
fresh uniform mark in $[0,1]$ is below its conditional plus probability,
and to minus otherwise. To determine a spin at time $t$ one follows
rings backwards to the neighbouring spins needed at each update.
The probability of a dependency path of $j$ successive rings is at
most $(6t)^j/j!$, by summing the expected counts of strictly ordered
ring times over at most $6^j$ paths. This tends to zero, so a finite
observation uses almost surely only finitely many updates. In particular
the process is the local limit of dynamics updating in growing cubes
with the exterior frozen at its initial values. Each such dynamics is
reversible for $\mu$ by conditioning on the exterior. Passing to the
limit for bounded local tests gives stationarity and reversibility.

Run processes from $\xi$ and from an independent sample of $\mu$
with common clocks and marks. At each $x$, compare both processes
inside $x+Q_r$ with the two chains having respectively all-plus
and all-minus starts and corresponding fixed exterior spins.
The conditional plus probability is increasing in each neighbour,
so the two finite chains bound both processes pointwise. Thus the
chance of disagreement at $x$ is at most half the difference of the
extremal means there.

By the worst-start estimate in Section~\ref{sec:tmix}, each extremal
chain is within $r^{-2}$ in total variation of its own equilibrium
once $t\ge C_0r^\eta\log r$, since the volume is $(2r+1)^3$.
The two equilibrium means are opposite by spin reversal. The plus
mean equals $p_{r+1}$ in \cite[p.~83, Theorem~14.4, (14.9)]{Huang}, where
$\partial Q_s$ is the layer $|x|_\infty=s$: fixing the exterior of $Q_r$ to
plus has the same effect as fixing $\partial Q_{r+1}$ to plus. Hence it is at
most $C\sqrt{A_{r+1}}\le C\sqrt{A_r}$, since $A_{r+1}\asymp A_r$ by (7.12). With the critical averages
$A_s$ of Section~\ref{sec:lower}, the disagreement probability is
therefore at most
\[
 C\sqrt{A_r}+2r^{-2}\le C' r^{-p_-/2}
\]
by \cite[p.~54, (7.12)]{Huang} at inner radius one.

For all large $t$ take $r=\lfloor c(t/\log t)^{1/\eta}\rfloor$
with $c>0$ sufficiently small that $C_0 r^\eta\log r\le t$.
A union bound for the same two infinite processes over $x\in S$
proves the first assertion. Finally, by reversibility,
\[
 \operatorname{Cov}_\mu(f,P_t f)
 =\|P_{t/2} f-\mu[f]\|_{L^2(\mu)}^2 .
\]
The first bound controls the norm before squaring by
$2\|f\|_\infty$ times the uniform marginal distance at $t/2$.
Enlarging the constants covers bounded $t\ge2$ in both estimates.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.


\begin{thebibliography}{99}
\bibitem{LS} E.~Lubetzky and A.~Sly, Critical Ising on the square lattice mixes in polynomial time,
  Comm.\ Math.\ Phys.\ 313 (2012), 815--836; arXiv:1001.1613.
\bibitem{BD} R.~Bauerschmidt and B.~Dagallier, Log-Sobolev inequality for near critical Ising models,
  Comm.\ Pure Appl.\ Math.\ 77 (2024), 2568--2576; arXiv:2202.02301.
\bibitem{AALV} D.~Aharonov, I.~Arad, Z.~Landau and U.~Vazirani, The detectability lemma and quantum gap amplification,
  STOC 2009; arXiv:0811.3412.
\bibitem{AAV} A.~Anshu, I.~Arad and T.~Vidick, Simple proof of the detectability lemma and spectral gap amplification,
  Phys.\ Rev.\ B 93 (2016), 205142; arXiv:1602.01210.
\bibitem{GH} D.~Gosset and Y.~Huang, Correlation length versus gap in frustration-free systems, Phys.\ Rev.\ Lett.\ 116 (2016),
  097202; arXiv:1509.06360.
\bibitem{MSW} R.~Masaoka, T.~Soejima and H.~Watanabe, Rigorous lower bound of the dynamical critical exponent of the Ising model,
  J.\ Stat.\ Phys.\ 192 (2025), no.~6, Paper No.~76; arXiv:2502.09908.
\bibitem{Cesi} F.~Cesi, Quasi-factorization of the entropy and logarithmic Sobolev inequalities for Gibbs random fields,
  Probab.\ Theory Related Fields 120 (2001), 569--584.
\bibitem{DPP} P.~Dai Pra, A.~M.~Paganoni and G.~Posta, Entropy inequalities for unbounded spin systems, Ann.\ Probab.\ 30
  (2002), 1959--1976.
\bibitem{CMT} P.~Caputo, G.~Menz and P.~Tetali, Approximate tensorization of entropy at high temperature, Ann.\ Fac.\ Sci.\
  Toulouse Math.\ (6) 24 (2015), 691--716.
\bibitem{Martinelli} F.~Martinelli, Lectures on Glauber dynamics for discrete spin models, in: Lectures on Probability Theory
  and Statistics (Saint-Flour, 1997), Lecture Notes in Math.\ 1717, Springer, 1999, 93--191.
\bibitem{MO} F.~Martinelli and E.~Olivieri, Approach to equilibrium of Glauber dynamics in the one phase region.~I. The
  attractive case, Comm.\ Math.\ Phys.\ 161 (1994), 447--486.
\bibitem{DSVW} M.~Dyer, A.~Sinclair, E.~Vigoda and D.~Weitz, Mixing in time and space for lattice spin systems: a combinatorial
  view, Random Structures Algorithms 24 (2004), 461--479.
\bibitem{Hu} H.~Hu, Polynomial rate of relaxation for the Glauber dynamics of infinite-volume critical Ising model,
  Electron.\ Commun.\ Probab.\ 30 (2025), 1--12; arXiv:2410.23974.
\bibitem{ADS} M.~Aizenman, H.~Duminil-Copin and V.~Sidoravicius, Random currents and continuity of Ising model's spontaneous
  magnetization, Comm.\ Math.\ Phys.\ 334 (2015), 719--742; arXiv:1311.1937.
\bibitem{Liggett} T.~M.~Liggett, Interacting Particle Systems, Grundlehren der mathematischen Wissenschaften 276, Springer,
  New York, 1985.
\bibitem{GJ} H.~Guo and M.~Jerrum, Random cluster dynamics for the Ising model is rapidly mixing, Ann.\ Appl.\ Probab.\ 28
  (2018), 1292--1313; arXiv:1605.00139.
\bibitem{Ullrich} M.~Ullrich, Comparison of Swendsen--Wang and heat-bath dynamics, Random Structures Algorithms 42 (2013),
  520--535; arXiv:1105.3665.
\bibitem{GoelOrd} D.~Goel, The spontaneous magnetization of the 3D Ising model vanishes with exponent $\Delta/(3-E)$,
  preprint (2026), \href{https://doi.org/10.5281/zenodo.25367927}{doi:10.5281/zenodo.25367927}
\bibitem{Huang} T.~C.~Huang, Construction of the three-dimensional Ising conformal field theory, hexagon:2612.02399v1 (2026).
\end{thebibliography}
\end{document}